\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[left=1.02in,right=1.02in,top=.87in,bottom=.89in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{flafter}
\definecolor{inkaccent}{HTML}{175777}
\hypersetup{linkcolor=inkaccent,citecolor=inkaccent,urlcolor=inkaccent}
\hypersetup{pdftitle={The heating cost of a number-conserving chiral filter},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]

\newcommand{\dd}{\,\mathrm d}
\newcommand{\dm}{\,\mathrm d\mu}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\id}{\mathbf 1}

\newcommand{\Gam}{\Gamma_{\pi}}
\newcommand{\pwr}{\mathcal P}
\title{The heating cost of a number-conserving chiral filter}
\author{Mark Gladden - Astra 6.2\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A local number-conserving bath can give the two Fermi points of a sine band very different lifetimes. What does this cost the filled sea? At fixed support we bound its initial heating power per physical length from below by a positive multiple of the mirror linewidth times the velocity divided by the squared lattice spacing. The bound allows arbitrary local number-conserving jumps when the annihilator dynamics closes as an operator identity. For three consecutive sites and exact zero-momentum darkness, the sharp multiplier is five divided by twelve pi. A sum of squares identifies the unique dissipative direction attaining it. A nonunital reset and a Hermitian monitor have identical linewidths at every momentum but inject different powers. Neither attains the optimal three-site ratio. For Hermitian quadratic jumps we also prove convergence of the energy at fixed positive time to the half-occupation value as the mirror linewidth diverges. Within real rank-one Hermitian jumps we determine the optimal initial power per mirror linewidth at every support size. It decays as the inverse squared support. It gives an upper construction, not a matching unrestricted lower bound at increasing range.
\end{abstract}
\section{Two Fermi points, one short lifetime}
An occupation monitor that distinguishes the antisymmetric combination of two adjacent orbitals from its complement is blind to a spatially constant wave. A staggered wave occupies the monitored combination and decays rapidly in a retarded measurement. This observation does not say how the same monitor acts on a filled band. In fact it excites particles across the Fermi surface throughout the sampled volume, not just at a Fermi point. We quantify that cost for translated monitors at every site in one dimension.

Use spinless lattice fermions of spacing \(a>0\), velocity \(v>0\), and \(\hbar=1\). The Hamiltonian is \(H_a=(v/a)\widehat h\), where \(\widehat h=\sum_q\sin q\,c_q^\dagger c_q\) is the second quantization of \(h\). Write \(\mathrm d\mu(q)=\mathrm d q/(2\pi)\) on \((-\pi,\pi]\). At each cutoff we pass from periodic rings to the translation-invariant infinite chain before taking any \(a\to0\) limit. The initial negative-energy sea has occupation \(n_0(q)=\id_{\{\sin q<0\}}\). Values at the two endpoints do not affect a thermodynamic integral. The initial dimensionless energy per site is \(-1/\pi\). Denote by \(\Delta e_a(t)\) the excitation energy above this initial value \emph{per physical length}. A dimensionless site energy thus acquires the factor \(v/a^2\), not \(v/a\).

The adjoint Lindblad generator uses the convention
\[
  \mathcal L^\dagger O=i[H_a,O]
       +\sum_{x,\mu}\big(L_{x\mu}^\dagger O L_{x\mu}
                -\tfrac12\{L_{x\mu}^\dagger L_{x\mu},O\}\big).
\]
Here \(x\) runs over cells, \(L_{x\mu}\) is the translate of a jump on at most \(R\) consecutive sites, and each jump commutes with particle number. This last assumption is stronger than covariance of the master equation under a global change of phase. Each cutoff has a finite number of channel species and time-independent coefficients, which include square roots of the rates. Their values and number may depend on the cutoff. We use the \emph{amplitude} linewidth (not the full width at half maximum): exact linear response in this paper means the operator identity
\begin{equation}
 \mathcal L^\dagger c_q=(-i\omega(q)-\Gamma(q))c_q,\qquad
 \Gam=\Gamma(\pi).
 \label{lin}
\end{equation}
In particular the retarded anticommutator \(-i\id_{t>0}\langle\{e^{t\mathcal L^\dagger}c_q,c_q^\dagger\}\rangle\) is independent of filling. The conventional plane-wave notation denotes the Fourier multiplier of the real-space identity. No odd expectation in a physical state is required.

Sections~\ref{bond}--\ref{local} separate the exact spectroscopy from the initial energy cost. Section~\ref{sharp} gives a sharp three-site inequality for all admissible operators, rather than just for measurements of occupations. Section~\ref{control} shows why that enlargement matters. Sections~\ref{range} and~\ref{time} treat two different limits: increasing support for a special initial-power problem, and increasing damping at fixed support for a finite-time problem.

Sine dispersion with imaginary cosine damping already occurs in non-Hermitian band models \cite{bessho}; open-system spectral and state diagnostics can differ \cite{okuma}. We do not claim the band shape. Closure of correlator equations for quadratic noise is also established \cite{eisler,zunkovic,barthel}; it does not by itself bound the energy cost of a prescribed linewidth. Heating under a \emph{single} dephasing impurity in a fermionic wire \cite{dolgirev} involves a different spatial limit. Local-faithfulness tests for dissipative pure-state preparation \cite{karuvade}, finite-rate obstructions for finite-range topological-state preparation \cite{goldstein}, and the distinction between local disturbance and state-selective decoherence \cite{unruh} all bear on the question. Our bound relates an initially filled ground state's disturbance to a specified all-filling linewidth, and identifies an optimal local dissipative direction.

\section{An exactly soluble bond monitor}\label{bond}
Take \(b_x=(c_x-c_{x+1})/\sqrt2\), \(L_x=\sqrt\kappa\,b_x^\dagger b_x\). Write \(Q_A=c^\dagger A c\). Since \([Q_A,c]=-Ac\), a Hermitian jump \(Q_A\) acts on \(c\) by \(-A^2c/2\). Each bond one-particle matrix is a projector \(P_x\), and \(\sum_xP_x\) has symbol \(s(q)=1-\cos q\). Thus
\[
 G^R(q,\omega)=\frac{1}{\omega-(v/a)\sin q+i\kappa s(q)/2},
 \qquad \Gam=\kappa .
\]
In the scaling \(\kappa\to\infty,\ \kappa a^2\to0\), the pole near \(q=ap\) tends to \(vp\) at fixed \(p\); near \(q=\pi+ap\) its real part tends to \(-vp\), but \(\Gamma/\kappa\to1\). The other branch has not been removed from the lattice Hamiltonian.

For translation-invariant covariance \(C_{ij}=\langle c_j^\dagger c_i\rangle\), the double commutator of the projectors gives
\[
 \partial_t n(q)=\kappa s(q)\bigg[\int s(p)n(p)\dm(p)-n(q)\bigg].
\]
The equations preserve \(n(q)+n(-q)=1\) for this initial sea because \(s\) is even with mean one. The integral is consequently \(1/2\), and
\[
 n_t(q)=\tfrac12+[n_0(q)-\tfrac12]e^{-\kappa t(1-\cos q)}.
\]
With \(u=1-\cos q\) on the positive half-circle, integration against \(\sin q\) gives
\begin{equation}
 \Delta e_a(t)=\frac{v}{2\pi a^2}
 \left[2-\frac{1-e^{-2\kappa t}}{\kappa t}\right],\qquad
 \dot e_a(0)=\frac{\kappa v}{\pi a^2}. \label{bondcost}
\end{equation}
At fixed \(t>0\) the excess approaches \(v/(\pi a^2)\) to relative error \(o(1)\) when \(\kappa\to\infty\). It is positive even after subtracting the ground-state energy.

Figure~\ref{fig:bond} places the retarded linewidth beside the filled-sea energy it does not by itself determine.
\begin{figure}[htbp]\centering
\includegraphics[width=.97\linewidth]{figures/bond.pdf}
\caption{Exact bond-monitor predictions. (a) The normalized amplitude linewidth vanishes at the origin and reaches one at the zone boundary. (b) The dimensionless excess energy \(\pi a^2\Delta e_a(t)/v\) from \eqref{bondcost} approaches the dashed line at long times. Both panels describe the same translated two-site monitor.}\label{fig:bond}
\end{figure}

\section{Fixed support and initial power}\label{local}
Put \(u(q)=(1,e^{iq},\ldots,e^{i(R-1)q})^T\). For any number-conserving block operator \(L\) let \(L^{(1)}\) be its one-particle block, \(\lambda_0\) its vacuum entry, and \(B_L=L^{(1)}-\lambda_0 I\). Define
\begin{equation}
 d_R(L)=\tfrac12\|B_Lu(\pi)\|^2,\qquad
 q(L)=\langle L^\dagger[\widehat h,L]\rangle_0,\qquad
 \pwr=a^2\dot e_a(0)/v. \label{qd}
\end{equation}
The commutator is local even in infinite volume. On a ring with ground-state energy \(E_0\) for \(\widehat h\), the form is \(q(L)=\|(\widehat h-E_0)^{1/2}L|\mathrm{FS}\rangle\|^2\). This is an unnormalized excitation energy, not an energy conditioned on a jump; the infinite-chain expression is its local thermodynamic limit. The two halves of the anticommutator in the dissipator have the same expectation initially. Hence \(\pwr=\sum_\mu q(L_\mu)\).

\begin{theorem}\label{localth}
For each fixed \(R\), there exists \(b_R>0\) such that a translated, strongly number-conserving family obeying \eqref{lin} satisfies \(\pwr\ge b_R\Gam\). Neither unitality nor a bound on jump degree other than finite support is required. No estimate uniform in \(R\) is implied.
\end{theorem}
\begin{proof}
Write \(L=B+\lambda_0 I\) on the block (so \(B^{(1)}=B_L\)). Its dissipator equals that for \(B\) plus the Hamiltonian term with \(H_{\rm sh}=i(\overline{\lambda_0}B-\lambda_0B^\dagger)/2\). That commutator has zero initial energy expectation and contributes only an anti-Hermitian term to the vacuum-to-one-particle drift. For a jump now zero on the vacuum, taking \(\langle0|\mathcal D^\dagger c_i|j\rangle\) gives \(-(B_L^\dagger B_L)_{ij}/2\). Translation and the exact global closure give
\begin{equation}
 \Gamma(q)=\tfrac12\sum_\mu\|B_{L_\mu}u(q)\|^2.
 \label{width}
\end{equation}
Without closure this vacuum matrix element alone does not determine the finite-density response.

We show that \(q\) is positive definite modulo scalars. A local number-conserving polynomial acting on the sea creates, besides its scalar component, finitely many particle-hole sectors with square-integrable momentum wavefunctions. In each nonempty sector the excitation energy is a sum of \(|\sin q|\) over particles and holes. Its zero set has measure zero, so zero expectation implies that the vector has only a vacuum-of-excitations component. The reduced state of the sea on the \(R\) sites is faithful: the squared modulus of the Fourier polynomial of any nonzero block orbital has positive integral on each open Fermi half-arc. Thus all eigenvalues of the compressed Fermi projection are strictly between zero and one. Diagonalizing this covariance, the block quasi-free density has every product of occupied and unoccupied mode probabilities strictly positive. If \((L-\lambda I)|\mathrm{FS}\rangle=0\), faithfulness of this density applied to \((L-\lambda I)^\dagger(L-\lambda I)\) forces \(L=\lambda I\) on the block.

On the finite-dimensional quotient by scalars, the level set \(q=1\) is compact. The continuous nonnegative form \(d_R\) has finite maximum there. Its reciprocal supplies \(b_R\) whenever \(d_R\) is nonzero, and the zero-linewidth case is immediate. Sum the individual form inequalities and use \eqref{width}. Maximizing \(d_R\) over all jumps is a relaxation since a single optimizing jump need not induce exact closure.
\end{proof}

For the more restrictive Hermitian quadratic class \(L=Q_A\), the calculation is explicit. Write \(a_A(k,p)=u(k)^\dagger A u(p)\). Acting on the sea, the nonconstant part of \(Q_A\) creates one particle-hole pair, so
\begin{align}
 Q_R(A)&=\int_0^\pi\!\!\dm(k)\int_{-\pi}^0\!\!\dm(p)
       (\sin k-\sin p)|a_A(k,p)|^2,\nonumber\\
 D_R(A)&=\tfrac12\|Au(\pi)\|^2. \label{particle}
\end{align}
Here \(Q_R\) denotes a quadratic form on matrices, not a second-quantized operator. The physical power is \(v/a^2\) times the sum of these forms. By \eqref{width}, darkness at zero momentum means \(Au(0)=0\) for every channel, with no cancellation. For \(R\ge2\) the best dark Hermitian-quadratic multiplier is
\[
 C_R=\inf_{A=A^\dagger,\,Au(0)=0,\,D_R(A)>0} Q_R(A)/D_R(A)>0 .
\]
Indeed \(a_A\) cannot vanish on a product of open arcs unless all its coefficients vanish. Thus \(Q_R\) is positive definite. Maximizing \(D_R\) on the compact unit ellipsoid shows that a single translated matrix attains the infimum. Adding channels cannot improve the ratio.

\section{Three sites and a sharp rigidity inequality}\label{sharp}
\begin{theorem}\label{three}
Under the hypotheses of Theorem~\ref{localth}, suppose all blocks have at most three consecutive sites and \(\Gamma(0)=0\). Then
\[
  \pwr\ \ge\ \frac{5}{12\pi}\Gam .
\]
This is sharp even allowing nonunital generators and nonquadratic jumps. At nonzero width, equality forces all scalar-shifted jumps to lie in a single Hermitian quadratic direction, up to complex amplitudes and channel mixing. For two consecutive sites the sharp constant is \(1/\pi\).
\end{theorem}

\subsection{Darkness and closure on the active modes}
For a normalized fermion \(f\), the Lindblad product defect on \((f^\dagger,f)\) is
\[
 \mathcal L^\dagger(f^\dagger f)-(\mathcal L^\dagger f^\dagger)f-
 f^\dagger\mathcal L^\dagger f
     =\sum_{x,\mu}[f,L_{x\mu}]^\dagger[f,L_{x\mu}].
\]
Add the same identity with \(f\) replaced by \(f^\dagger\). If \(f\) evolves only by a phase, the CAR make the sum zero. Each jump then commutes with \(f\) and \(f^\dagger\) separately. The infinite plane wave is not normalized. Instead periodize the real-space operator identity on a ring much longer than the stencil. Its coefficients are finite range, so neither the surviving linear terms nor the cancellation of nonlinear terms changes under periodization. The normalized zero mode \(f=N^{-1/2}\sum_jc_j\) on this ring then evolves by a phase. Even operators on a block commute with exterior annihilators, so a three-site jump commutes with the block-uniform mode \(b_0=(c_0+c_1+c_2)/\sqrt3\) and its adjoint. It acts trivially on this spectator and number-conservingly on just two active modes
\[
 b_1=(c_0-2c_1+c_2)/\sqrt6,\qquad b_2=(c_0-c_2)/\sqrt2 .
\]
Write \(n_i=b_i^\dagger b_i\). Up to its vacuum scalar, the most general such operator is \(L=xF_1+yF_2+zF_3+wF_4+tF_5\), with complex coefficients and
\[
 (F_1,F_2,F_3,F_4,F_5)
 =(n_1,n_2,b_1^\dagger b_2+b_2^\dagger b_1,
       i(b_1^\dagger b_2-b_2^\dagger b_1),n_1n_2).
\]
This follows by specifying its one-particle \(2\times2\) matrix and its two-particle scalar. We retain the possible scalar-gauge Hamiltonian. After subtracting its quadratic part, which closes by itself and adds zero expected energy, it is \(\eta n_1n_2\) with \(\eta\) real.

Although closure is required only after summing over all translates, at three sites no local nonlinear term can survive. Indeed on two active modes the nonlinear, number-lowering normal monomials are proportional to \(b^\dagger_j b_2 b_1\), \(j=1,2\). In the action of one block on each \(c_i\), they take the form \(\sum_{l=0}^2 S_{il}c_l^\dagger b_2b_1\). All three site-pair minors of the matrix of the two displayed active modes are nonzero. For each \(l\) take the pair of annihilation sites complementary to \(l\). Its coefficient in the normally ordered result is a nonzero multiple of \(S_{il}\) and no other translate contains all three distinct sites. Normal monomials are linearly independent, and the total action is linear. Consequently \(S_{il}=0\) for all \(i,l\), after aggregation over species on one translated block. The argument does not assert channelwise closure or apply unchanged at higher range.

\subsection{An exact certificate}
Set \(v_\mu=(x_\mu,y_\mu,z_\mu,w_\mu,t_\mu)^T\),
\(K=\sum_\mu v_\mu v_\mu^\dagger\), \(G=\sum_\mu B_\mu^\dagger B_\mu\). Here the one-particle block and the two-particle scalar of the shifted jump are
\[
 B_\mu=\begin{pmatrix}x_\mu&z_\mu+iw_\mu\\z_\mu-iw_\mu&y_\mu\end{pmatrix},
 \qquad d_\mu=x_\mu+y_\mu+t_\mu.
\]
We record two real equations required for local closure:
\begin{align}
 \tfrac12 K_{55}-\Rea K_{15}+2\Rea K_{25}-6\Ima K_{34}&=0,\label{t1}\\
 \Ima K_{13}+\Ima K_{23}-\Ima K_{35}&=0. \label{t2}
\end{align}
For a direct way to check these equations use the basis \((|0\rangle,|1\rangle,|2\rangle,|12\rangle)\), where \(|12\rangle=b_1^\dagger b_2^\dagger|0\rangle\). The vacuum-to-one entries of the drift are the rows of \(-G/2\). Put \(u_1=(0,1)^T,\ u_2=(-1,0)^T\), the one-particle vectors \(b_i|12\rangle\). Matching the one-from-two entries requires for each \(i\)
\begin{equation}
 \sum_\mu d_\mu B_\mu^\dagger u_i-
 \tfrac12\big(G+\sum_\mu |d_\mu|^2 I\big)u_i-i\eta u_i
 =-\tfrac12\sum_{j=1}^2G_{ij}u_j . \label{matrixmatches}
\end{equation}
In particular, if \(P=\sum d_\mu B_\mu^\dagger\) and \(S=\sum|d_\mu|^2\), these say
\(P_{jj}=(S+G_{jj}-G_{3-j,3-j})/2+i\eta\) and
\(P_{12}=G_{12},\ P_{21}=G_{21}\).
Substitution of \(B,d\) gives \eqref{t1}--\eqref{t2}. For clarity, write \(X=\Rea K_{15}\), \(Y=\Rea K_{25}\), \(Z=\Ima K_{34}\). The two real diagonal equations reduce to \(2Z-Y-K_{55}/2=0\) and \(-2Z-X-K_{55}/2=0\), with signs fixed by the basis above; their linear span yields \eqref{t1}. The imaginary part of \(P_{12}+P_{21}=2\Rea G_{12}\) gives \eqref{t2}.

Let \(V\) be the site-to-active isometry with the coefficients of the two active modes as columns. Write \(h_b=V^\dagger h V,\ C_b=V^\dagger C V,\ g_b=V^\dagger h C V\), where \(C\) is the initial infinite Fermi projection. Half-arc Fourier integration gives
\begin{gather*}
 h_b=\begin{pmatrix}0&-i/\sqrt3\\ i/\sqrt3&0\end{pmatrix},
 \quad C_b=\tfrac12 I-\tfrac2\pi h_b,\qquad
 \delta=\det C_b=\tfrac14-\tfrac4{3\pi^2},\\
 g_b=\begin{pmatrix}-8/(9\pi)&-i/(2\sqrt3)\\i/(2\sqrt3)&-4/(3\pi)\end{pmatrix}.
\end{gather*}
In particular \(g_b\) is \emph{not} \(h_b C_b\). The energy terms crossing the edge of the block contribute. Its local one-particle-sector density matrix is \(C_b-\delta I\), since the probability of double occupation is \(\delta\). For the generator closing on the two active annihilators, the result is
\begin{equation}
 \pwr=\sum_\mu\Tr\big(h_b B_\mu(C_b-\delta I)B_\mu^\dagger\big)
        +\Tr\big((\delta h_b-g_b)G\big),\qquad
 D:=\Gam=\tfrac43 G_{11}. \label{tracepow}
\end{equation}
To see the first identity, decompose the one-particle Hamiltonian into its active block, its cross terms, and its complementary block. Only the first two change. The active block contributes the first trace minus \(\Rea\Tr[h_b G(C_b-\delta I)]\); on the two-particle sector its energy is scalar. The cross terms involve exactly one active operator and therefore contribute \(-\Rea\Tr[G(g_b-C_b h_b)]\) by the linear drift. Adding cancels the compressed products and leaves \eqref{tracepow}. The linewidth follows from \(V^\dagger u(\pi)=(4/\sqrt6,0)^T\) and \eqref{width}. This use of local closure is essential for the cross terms.

Define
\(\alpha=\sqrt3(1/6+8/(9\pi^2))\), \(\beta=3/\pi-4\pi\alpha^2/3\).
Expansion of \eqref{tracepow} gives
\begin{align*}
 \pwr={}&(8K_{11}+12K_{22}+32K_{33}+8K_{44}-12\Rea K_{12}
                    +8\Ima K_{34})/(9\pi)\\[-2pt]
         &\hspace{8mm}+2\alpha(\Ima K_{23}-\Ima K_{13}),\\
 D={}&\tfrac43(K_{11}+K_{33}+K_{44}-2\Ima K_{34}).
\end{align*}
Subtract \(5D/(12\pi)\), use \eqref{t1} and \eqref{t2}, and complete the square. The identity is
\begin{align}
 \pwr-\frac5{12\pi}D
 =\sum_\mu\bigg\{&
 \frac{|x_\mu-2y_\mu-2i\pi\alpha z_\mu-t_\mu/2|^2}{3\pi}
       +\beta|z_\mu|^2 \nonumber\\[-2pt]
 &+\frac{|w_\mu|^2}{3\pi}+\frac{|t_\mu|^2}{12\pi}\bigg\}. \label{sos}
\end{align}
Here \(81\pi^3\beta=-9\pi^4+147\pi^2-256>0\): the polynomial in \(\pi^2\) is concave and positive at both endpoints of \([9,10]\). Equality in \eqref{sos} forces \(z=w=t=0\) and \(x=2y\) in every channel. Conversely, \(L_*=\sqrt3(2n_1+n_2)/4\) attains \(D=1\) and \(\pwr=5/(12\pi)\). On two sites, removing the uniform mode leaves a single active fermion. A number-conserving operator on that mode is a scalar plus a multiple of its occupation. Equation~\eqref{bondcost} is then sharp. This proves Theorem~\ref{three}.

\section{Equal linewidth, different heating}\label{control}
Exact linear annihilator dynamics does not force Hermitian jumps. For example, with a passive Gaussian unitary kick \(L=\sqrt\gamma\,U\), \(U^\dagger cU=Wc\), put \(A=W-I\) on the block. Its local linear drift is \(\gamma A\), whose Hermitian part is \(-\gamma A^\dagger A/2\). The kick may change the coherent part too. Exact uniform-mode darkness means \(Au(0)=A^\dagger u(0)=0\). Counting the particles created above the Fermi arc and the holes created below it gives the dimensionless power \(\gamma\widetilde Q_R(A)\), where
\begin{align*}
 \widetilde Q_R(A)={}&\int_{k>0,p<0}\!\!\sin k\,|a_A(k,p)|^2\dm(k)\dm(p)\\
  &+\int_{k<0,p>0}\!\!(-\sin k)|a_A(k,p)|^2\dm(k)\dm(p).
\end{align*}
Indeed \(WCW^\dagger\) is the new one-particle projection, and \(W(I-C)W^\dagger\) is its complement. Their respective transition blocks only see \(A\). For Hermitian \(A\) exchange \(p,k\) in the second integral to recover \eqref{particle}. Analytic uniqueness makes \(\widetilde Q_R\) positive definite even on arbitrary complex matrices. Minimizing its ratio to \(D_R\) over all complex doubly dark matrices gives a positive lower bound for the kicks, not generally a physical kick attaining that minimum.

There is also noise not obtainable as any mixture of unitary kicks or Hermitian measurements. On an active block with \(m\) orbitals, for each odd \(n\) choose a unit \(n\)-particle state \(\psi_n\) and basis \(|n,\lambda\rangle\). Take
\[
 J_{n\lambda}=\sqrt\gamma\,|\psi_n\rangle\langle n,\lambda|.
\]
Each jump conserves number. The sum of \(J^\dagger J\) is \(\gamma\Pi_\mathrm{odd}\), and \(J^\dagger b_iJ=0\) since \(b_i\) switches parity. As \(\{\Pi_\mathrm{odd},b_i\}=b_i\), the drift is exactly \(-\gamma b_i/2\), independent of the targets. The sum of \(JJ^\dagger\) equals \(\gamma\sum_{n\ \mathrm{odd}}\binom mn|\psi_n\rangle\langle\psi_n|\), different from \(\gamma\Pi_\mathrm{odd}\) whenever an odd sector has dimension greater than one. The resulting block generator is then nonunital. Nonunitality of the translated sum must be checked separately, since local defects can cancel. Orthogonality of the active orbitals to the uniform block orbital preserves zero-momentum darkness.

On the two active orbitals of Section~\ref{sharp}, take the eigenmodes \(a_-,a_+\) of \(h_b\) with energies \(\mp1/\sqrt3\), and choose the lower one as target:
\[
 J_1=\sqrt\gamma\,a_-^\dagger a_+,\qquad
 J_2=\sqrt\gamma\,n_-(1-n_+).
\]
This pair and the single Hermitian monitor \(\sqrt\gamma(n_-+n_+)\) have the same complete translated linewidth profile. In both cases \(G=\gamma I\), \(D=4\gamma/3\). For the reset, the one-particle block of the recycled state is \(\gamma\Tr(C_b-\delta I)|-\rangle\langle-|\); for the monitor it is \(\gamma(C_b-\delta I)\). Substitution in \eqref{tracepow} gives
\begin{align*}
 \pwr_{\rm reset}/\gamma&=20/(9\pi)-1/(2\sqrt3)-8/(3\sqrt3\pi^2),\\
 \pwr_{\rm monitor}/\gamma&=8/(9\pi).
\end{align*}
Dividing by \(D/\gamma=4/3\) gives the power-to-linewidth ratios \(\pwr/\Gam\): approximately \(0.197015\) for the reset and \(2/(3\pi)\simeq0.212207\) for the monitor. Both exceed the sharp minimum \(5/(12\pi)\simeq0.132629\). The reset is genuinely nonunital also after translation. On one block its action on the identity is \(\gamma(n_- - n_+)\): this difference vanishes in the empty and doubly occupied sectors. Its one-particle matrix on the active modes is \(-\sqrt3\,\gamma h_b\), whereas the monitor has zero defect. At \(q=\pi/2\), the translated defect has symbol
\[
 -\sqrt3\,\gamma\,u(q)^\dagger V h_b V^\dagger u(q)=-4\gamma/\sqrt3\ne0 .
\]
Cooling within the active one-particle sector therefore reduces the energy injected into the sea at fixed spectroscopy without eliminating it.

Figure~\ref{fig:equal} separates the matched-profile comparison from the absolute optimum on three sites.

\begin{figure}[!htbp]\centering
\includegraphics[width=.95\linewidth]{figures/equal_width.pdf}
\caption{Three-site power costs. The reset and monitor have identical linewidth profiles at every momentum, yet the reset produces less initial heating. The diamond marks the sharp lower limit at nonzero mirror linewidth under the hypotheses of Theorem~\ref{three}; its optimizing channel need not share the other two profiles. Shading marks the excluded values.}\label{fig:equal}
\end{figure}

\section{Increasing range in the real rank-one class}\label{range}
A lower bound for every fixed block size is not a uniform estimate for growing blocks. The following upper construction makes the distinction quantitative.
\begin{theorem}\label{rankone}
For a dark real rank-one Hermitian matrix \(A=ff^T\) on \(R\ge2\) sites, with \(D_R(A)>0\), the minimum of \(Q_R/D_R\) is
\begin{equation}
 C_R^{(1)}=\frac1\pi\left[\frac1{m_e(m_e+1)}+
         \frac1{m_o(m_o+1)}\right]\sim\frac8{\pi R^2},\quad
 m_e=\lceil R/2\rceil,\quad m_o=\lfloor R/2\rfloor. \label{rankconstant}
\end{equation}
For even \(R\) an attaining family also has \(\Gamma(q)/\Gam\le\sin^2(q/2)\) for every \(q\).
\end{theorem}
\begin{proof}
Put \(F(q)=\sum_{j=0}^{R-1}f_j e^{ijq}\). Since \(f\) is real, \(|F|^2\) is even and its integral on each half-circle is \(\|f\|^2/2\). The separability of \(|a_A(k,p)|^2=|F(k)|^2|F(p)|^2\) reduces the quotient to
\[
 \frac{\int|\sin q|\,|F(q)|^2\dm(q)}{|F(\pi)|^2},
 \qquad F(0)=0.
\]
Write \(F(q)=g_e(e^{2iq})+e^{iq}g_o(e^{2iq})\). Translation by \(\pi\) changes the sign of the cross term, which thus integrates to zero. Darkness fixes \(g_e(1)=-g_o(1)\) and \(F(\pi)=2g_e(1)\neq0\). Normalize \(g_e(1)=1\). Each parity subproblem minimizes
\[
 \lambda_m=\min_{\deg g<m,\,g(1)=1}
       \int_0^{2\pi}\sin(\theta/2)|g(e^{i\theta})|^2\,\frac{\dd\theta}{2\pi}.
\]
Complex conjugation of coefficients and reversal preserve the norm and the real normalization. Averaging does not increase the squared norm, so one may use a real palindromic polynomial. Then \(e^{-i(m-1)\theta/2}g(e^{i\theta})=P(\cos(\theta/2))\), where \(P\) has degree at most \(m-1\) and parity \(m-1\bmod2\). Conversely the appropriate cosines span this parity subspace. This endpoint minimization is a classical Christoffel variational problem (cf.\ \cite[Thm.~9.2]{simon}); the lattice-specific step is the parity reduction. With \(x=\cos(\theta/2)\) the squared norm becomes \(\pi^{-1}\int_{-1}^1P(x)^2\dd x\), with \(P(1)=1\). For the Legendre polynomials \(P_\ell\), normalized by \(P_\ell(1)=1\), Cauchy--Schwarz in their orthogonal basis gives the reciprocal squared norm of endpoint evaluation. The kernel on this subspace has value
\[
 \sum_{\substack{0\le\ell\le m-1\\\ell\equiv m-1\ (2)}}(2\ell+1)/2
   =m(m+1)/4 .
\]
Thus \(\lambda_m=4/[\pi m(m+1)]\), and \(C_R^{(1)}=(\lambda_{m_e}+\lambda_{m_o})/4\).

For an explicit extremizer the normalized reproducing kernel at 1 is \(2P_m'(x)/[m(m+1)]\), by the telescoping Legendre derivative identity. Differentiate the generating function \((1-2xt+t^2)^{-1/2}\) in \(x\) and put \(x=\cos(\theta/2)\). Factoring the denominator into its two conjugate factors and multiplying back the phase yields
\[
 g_m(z)=\sum_{j=0}^{m-1}\frac{2(3/2)_j(3/2)_{m-1-j}}{m(m+1)j!(m-1-j)!}z^j.
\]
All coefficients are positive and sum to one. Take \(g_e=g_{m_e}\), \(g_o=-g_{m_o}\). At even range \(F(q)=(1-e^{iq})g_m(e^{2iq})\), and \(|g_m|\le1\) by its positive coefficients. The linewidth ratio is \(|F(q)|^2/4\), giving the claim.
\end{proof}

Theorem~\ref{rankone} proves \(C_R\le C_R^{(1)}\), not the reverse. Already \(C_3^{(1)}=2/(3\pi)\) exceeds the unrestricted \(C_3\). For even \(R\) the low-momentum width is at most \(\Gam a^2p^2/4\) at \(q=ap\). For comparison, finite-dimensional calculations for the unrestricted dark Hermitian problem give
\begin{center}
\begin{tabular}{rrrrrrr}\toprule
\(R\)&2&3&4&6&10&14\\\midrule
\(R^2 C_R\)&1.27324&1.19366&1.16590&1.16981&1.19294&1.20935\\\bottomrule
\end{tabular}
\end{center}
The entries for \(R>3\) are numerical estimates, not certified minima or an asymptotic bound. A reproducible matrix form uses \(c_0=1/2,\ c_s=(1-(-1)^s)/(2\pi i s)\) for \(s\ne0\). At site difference \(s=i-j\) the three compressed matrices \(C_R^0,h_R,g_R\) have entries \(c_s,\ i(\delta_{s,1}-\delta_{s,-1})/2,\ (c_{s+1}-c_{s-1})/(2i)\), respectively. Multiplying the infinite matrices \(h,C\) before compression in the last expression gives
\[
 Q_R(A)=\Rea\Tr[h_R A C_R^0 A-A^2g_R].
\]
Polarize this and \(D_R\) in any real Hermitian basis of the uniform mode's orthogonal complement. The reciprocal of the top generalized eigenvalue of \((D_R,Q_R)\) yields the quoted entries. For the kick relaxation one instead uses \(\Rea\Tr[h_R A C_R^0 A^\dagger-g_R AA^\dagger]\) on doubly dark complex matrices. The numerical estimates of the unscaled relaxed lower bound \(\inf \widetilde Q_R/D_R\) at \(R=4,10,14\) are \(0.0725505,0.0118712,0.0061453\), respectively. Neither numerical trend establishes an unrestricted inverse-square lower bound.

Figure~\ref{fig:support} compares the two optimization domains without extrapolating the numerical minimum beyond its computed range.
\begin{figure}[htbp]\centering
\includegraphics[width=.96\linewidth]{figures/support.pdf}
\caption{Initial power per mirror linewidth, multiplied by \(R^2\). The blue line connects the exact real rank-one optima from \eqref{rankconstant} at successive integer supports \(2\le R\le128\); filled dots mark selected values. Open diamonds show computed dark Hermitian minima for \(2\le R\le14\) (numerical estimates for \(R>3\)); the two classes coincide at \(R=2\). Only the rank-one values are asserted to approach \(8/\pi\) on this scale.}\label{fig:support}
\end{figure}

\section{Finite time at fixed lattice support}\label{time}
\begin{theorem}\label{fint}
For a family of translated Hermitian quadratic jumps of bounded fixed support \(R\), assume \(\Gam(a)\to\infty\). Then for every fixed \(t>0\),
\[
 \|n_a(\cdot,t)-1/2\|_{L^2(\mu)}\to0,\qquad
 \Delta e_a(t)=\frac{v}{a^2}\left[\frac1\pi+o(1)\right].
\]
Neither exact darkness nor cutoff-independent matrices, rates or channel counts are necessary.
\end{theorem}
\begin{proof}
The double commutator on quadratic observables gives on diagonal covariances
\[
 \partial_t n(k)=\int W(k,p)\,[n(p)-n(k)]\dm(p),\qquad
 W(k,p)=\sum_\mu|u(k)^\dagger A_\mu u(p)|^2 .
\]
The free drift is zero on these covariances. The kernel is symmetric by Hermiticity. Let \(T=\sum_\mu\|A_\mu\|_F^2\); disregard the trivial zero-rate case. Expand \(A_\mu\) in a real Hilbert--Schmidt orthonormal basis of Hermitian matrices. The normalized Gram matrix of the real coefficient vectors is positive semidefinite of trace one. All possible such matrices \(K\) form a fixed compact set, regardless of channel count. Denote the positive generator with kernel \(W/T\) by \(L_K\). The map \(K\mapsto L_K\) is operator-norm continuous, since both the multiplication and integral parts arise from bounded kernels depending linearly on finitely many entries.

Each nonzero local matrix has a nonzero trigonometric polynomial amplitude, whose zero set has product measure zero. Thus \(W/T>0\) almost everywhere for every normalized \(K\), by taking any Gram decomposition. The Dirichlet form is
\[
 \langle f,L_K f\rangle=\tfrac12\iint (W/T)(k,p)
              |f(k)-f(p)|^2\dm(k)\dm(p).
\]
Its nullspace consists exactly of constants. For \(f=n_0-1/2\), of mean zero, the spectral theorem gives \(\|e^{-sL_K}f\|_2\to0\) as \(s\to\infty\). No spectral gap need be assumed. For integer \(m\ge1\) the functions \(K\mapsto\|e^{-mL_K}f\|_2^2\) are continuous on the compact parameter space, and decrease pointwise to zero. Dini's theorem gives uniform convergence. Contractivity extends it to all large real \(s\). Since \(\Gam\le RT/2\), the effective time \(T(a)t\) diverges. Finally integrate \(n_a-n_0\) against \(\sin q\); the old mean was \(-1/\pi\) and the constant occupation contributes zero.
\end{proof}

If instead \(\Gam\ge\gamma>0\), then for fixed \(R,t,\gamma\) the dimensionless excitation energy at \(t>0\) is uniformly positive. For bounded \(T\), the lower bound \(T\ge2\gamma/R\) gives a compact parameter and time interval. For each point on it, the Markov evolution of \(n_0\) has strictly positive occupation on almost every initially empty mode: in the time-ordered expansion around the bounded escape-rate multiplication operator the one-transition term from the occupied arc has strictly positive kernel. There is likewise a positive hole probability on the occupied arc. The resulting energy is strictly positive and continuous on that compact set. For unbounded \(T\) use the uniform convergence in the proof. Neither conclusion concerns the complete many-body state or a support size growing with the cutoff.

\section{Scope of the obstruction}
A direct spectral variant on a three-dimensional cubic lattice takes \(h_a(\mathbf q)=(v/a)\sum_{r=1}^3\sin q_r\,\sigma_r\). Monitor independently the occupation of \((c_{x,s}-c_{x+e_r,s})/\sqrt2\) for each direction \(r\) and spin \(s\), with common rate \(\kappa\). The bond calculation adds the damping symbol \(\kappa\sum_r(1-\cos q_r)I_2/2\) to the retarded inverse with a factor \(i\). Of eight naive Weyl nodes the origin is undamped, and a node with \(m\) components at \(\pi\) has width \(m\kappa\). This identity describes only zero-field retarded propagation. It neither extends the one-dimensional power bounds nor shows a gauge anomaly or Ward identity for the bath.

The one-dimensional results separate three resources: linewidth, support in lattice sites, and energy per physical length. At fixed support and for a prescribed linewidth, non-Gaussian and nonunital jumps do not remove the initial cost. A lower bound \(C_R\gtrsim R^{-2}\) at unrestricted increasing range would yield a physical-footprint bound proportional to \(v\Gam/(Ra)^2\). The fixed-dimensional compactness argument does not prove such a statement. The finite-time compactness theorem likewise supplies no convergence rate uniform across changing dimensions. Thus a selective retarded spectrum is possible here without a healthy low-energy vacuum, but the results are not a regulator-independent doubling theorem.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at the EQP.ai research laboratory, selected the problems, substantially developed research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations and review. Astra 6.2 assisted with checking the calculations, reference comparisons, and manuscript preparation. Gemini Neon High independently reviewed the manuscript. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}